\documentclass[a4paper,reqno,11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xurl,booktabs}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\N}{N}
\allowdisplaybreaks[2]

\title[Uniform polynomial bounds for Hilbert irreducibility]
{Uniform polynomial bounds for Hilbert irreducibility under GRH}
\date{}

\author[Q.~Tang]{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P. R. China}
\email{tangquanyu827@gmail.com}

\author[L.~Wu]{Lei Wu}
\address{School of Mathematics, Sichuan University, Chengdu 610064, P. R. China}
\email{leiwu0829@163.com}

\author[S.~Xu]{Shenhao Xu}
\address{Technical College for the Deaf, Tianjin University of Technology, Tianjin, P. R. China}
\email{shenhaoxu7172@stud.tjut.edu.cn}

\begin{document}

\begin{abstract}
Assuming GRH for Dedekind zeta functions of number fields of degree at most $\deg P$, we bound the number of bad specializations of $P\in\mathbb Z[X,Y]$ irreducible in $\mathbb Q(X)[Y]$, with uniform polynomial dependence on its total degree and logarithmic coefficient height. We deduce a polynomial bound for a prime specialization that preserves irreducibility and $Y$-degree, answering the logarithmic-height version of Waldschmidt's question under GRH.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Hilbert's irreducibility theorem \cite{Hilbert} asserts, in one of its
classical forms, that if $P\in\Q[X,Y]$ is irreducible in $\Q(X)[Y]$ and
has positive degree in $Y$, then there are infinitely many positive
integers $t$ for which $P(t,Y)$ remains irreducible over $\Q$. The theorem
is fundamental to the inverse Galois problem, but its qualitative
statement gives no indication of how large the first such integer may
be. Quantitative versions were developed by Fried \cite{Fried} and
Cohen \cite{Cohen}, among others. Schinzel and Zannier \cite{SZ} studied
explicit bounds for the least integral specialization and discussed
earlier bounds of Cohen and D\`ebes; see also \cite{Debes96}. Under GRH, Cohen \cite[Theorem~2.5(iii)]{Cohen} had already
obtained a bound of order $(\log(2H))^4$ for the least admissible
specialization of a single polynomial of fixed degree, where
$H$ is the coefficient height; see also \cite[p.~294]{SZ}.
The issue addressed here is the simultaneous polynomial
dependence on the degree and the logarithmic height.

For a nonzero integral polynomial $P$, let $H(P)$ denote the maximum
of the absolute values of its coefficients, and let $\deg P$ denote
its total degree. Waldschmidt raised the question of polynomial
dependence on the degree and height in his survey of open Diophantine
problems \cite[Question 3.26, p.~279]{Waldschmidt} (Conjecture~3.26 in
the arXiv version). Following the formulation of D\`ebes and Walkowiak
\cite[\S2.1]{DW}, we consider the logarithmic height version, with the
additional requirement that specialization preserve the degree in $Y$.

\begin{problem}\label{prob:waldschmidt}
Do there exist absolute constants $C,A>0$ such that every
$P\in\Z[X,Y]$ of positive $Y$-degree, irreducible in $\Q(X)[Y]$,
admits a positive integer
\[
 t\le C\bigl(2+\deg P+\log(2H(P))\bigr)^A
\]
for which $P(t,Y)$ is irreducible over $\Q$ and
$\deg P(t,Y)=\deg_Y P$?
\end{problem}

Walkowiak \cite{Walkowiak} obtained bounds polynomial in the degree
in the parameter and in the logarithmic height, but exponential in
the degree in the remaining variable. D\`ebes and Walkowiak \cite{DW}
related the degree dependence to the subgroup structure of the
Galois group and established polynomial bounds for several classes
of polynomials. Further effective results based on reduction and
specialization were obtained by D\`ebes \cite{Debes16}. More recently,
Paredes and Sasyk \cite[Theorem~1.1]{PS} established bounds over global
fields with the optimal square-root dependence on the size of the
specialization parameter in the general one-parameter case. Their Theorems~1.3 and~1.5
also address preservation of Galois groups. Cluckers, D\`ebes, Hendel,
Nguyen and Vermeulen \cite[Theorem 1.10]{CDHNV} developed higher-dimensional
quantitative forms; in the bivariate case, their displayed bound has
exponential dependence on the total degree. These results do not, in
full generality, give the absolute polynomial dependence in
Problem~\ref{prob:waldschmidt}.

For a number field $K$, the generalized Riemann hypothesis (GRH)
for its Dedekind zeta function asserts that every zero of $\zeta_K(s)$
in the strip $0<\Re(s)<1$ has real part $1/2$.
A recent preprint \cite[Theorem~1.1]{OAI} announces a proof for all
number fields. We retain GRH as an explicit hypothesis in our main
results and use it only for fields of degree at most $\deg P$.

For the polynomial $P$ in Problem~\ref{prob:waldschmidt}, put
\[
 d=\deg P,\qquad H=H(P),\qquad M=2+d+\log(2H).
\]
For an integer $T\ge1$, let $E_P(T)$ be the number of integers
$1\le t\le T$ for which $P(t,Y)$ is zero, has degree smaller than
$\deg_Y P$, or is reducible over $\Q$.

\begin{theorem}\label{thm:main}
Let $P\in\Z[X,Y]$ have positive degree in $Y$ and be irreducible
in $\Q(X)[Y]$. Assume GRH for the Dedekind zeta functions of number
fields of degree at most $d=\deg P$. Then, for every integer $T\ge1$,
\begin{equation}\label{eq:main}
 E_P(T)\ll \sqrt T\,d^2\bigl(M+\log(2T)\bigr)\log(2T),
\end{equation}
where the implied constant is absolute and effective.
\end{theorem}

\begin{corollary}\label{cor:prime}
Under the hypotheses of Theorem~\ref{thm:main}, there is a positive
prime $t$ such that $P(t,Y)$ is irreducible over $\Q$,
$\deg P(t,Y)=\deg_Y P$, and
\begin{equation}\label{eq:primebound}
 t\ll d^4 M^2\bigl(\log(2M)\bigr)^4.
\end{equation}
The implied constant is absolute and effective.
\end{corollary}

If primality is not required, the same exceptional-set estimate gives
a positive integer $t\ll d^4M^2(\log(2M))^2$: take
$T=\lceil C d^4M^2(\log(2M))^2\rceil$ with $C$ sufficiently large
and compare $E_P(T)$ directly with $T$. Since $d\le M$, the
right-hand side of \eqref{eq:primebound} is
$O(M^7)$. Thus Corollary~\ref{cor:prime} answers the logarithmic height
version of Waldschmidt's question affirmatively under GRH. It also provides a prime specialization. In related recent work
under GRH, Goel \cite[Theorem~A]{Goel} considers the stronger
requirement of preserving the entire Galois group, together with
prescribed local conditions, obtaining bounds with group-dependent
constants. Our result concerns irreducibility and gives absolute
polynomial dependence on the degree and the logarithmic height.
The exponent $1/2$ of $T$ in \eqref{eq:main} is optimal up to
logarithmic factors. Indeed, for $P=Y^2-X$, the bad positive integers
are exactly the perfect squares, so $E_P(T)=\lfloor\sqrt T\rfloor$.
We do not seek optimal exponents for $d$ or $\log(2H)$.

The proof compares two averages of the number of roots of a
specialized polynomial modulo a prime. On the one hand, the prime
ideal theorem under GRH detects the number of irreducible factors
of $P(t,Y)$ outside a finite exceptional set. This use of prime
ideal averages is familiar from the work of Breuillard and Varj\'u
\cite[Theorem~8 and \S\S2--4]{BV} on random polynomials.
On the other hand, after removing the polynomial content in $X$,
averaging over residue classes of the parameter leads to the
number of points on an affine plane curve irreducible over $\Q$.
Even when this curve is not geometrically irreducible, its
geometric components form a single Galois orbit. The coefficient
field of one normalized component supplies a second application
of the prime ideal theorem. The use of effective Noether forms
keeps the primes of bad reduction under control. Finally, a
nonnegative weight with compactly supported Fourier transform
gives exactly uniform mass in residue classes modulo primes
comparable to $T$.

The essential point is that every number field to which we apply
the prime ideal theorem has degree at most $d$. In particular,
we avoid applying effective Chebotarev estimates to a Galois
closure whose degree may be as large as $d!$.

Section~\ref{sec:prelim} contains the prime ideal and coefficient
estimates. In Section~\ref{sec:fibers} we estimate the prime average
for individual specializations, and in Section~\ref{sec:curve} we
estimate the corresponding average for the plane curve.
Section~\ref{sec:proof} combines the two estimates and proves the main
results, including the arithmetic progression version in
Corollary~\ref{cor:progression}. The dependencies of the principal steps are displayed in
Figure~\ref{fig:dependencies}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  b/.style={
    draw,
    rounded corners=1pt,
    align=center,
    inner sep=4pt,
    text width=3.9cm,
    minimum height=15mm,
    font=\small
  },
  a/.style={-{Stealth[length=2mm]},semithick},
  node distance=7mm and 5mm
]

\node[b] (weight)
  {Uniform weights in\\
   residue classes\\
   Lemma~\ref{lem:weight}};

\node[b,left=of weight] (fiber)
  {Specialization average\\
   Proposition~\ref{prop:fiber}};

\node[b,right=of weight] (curve)
  {Plane curve average\\
   Proposition~\ref{prop:curve}};

\node[b,above=of fiber,minimum height=18mm] (left)
  {Arithmetic estimates\\
   Lemmas~\ref{lem:primeideals}--\ref{lem:disc}};

\node[b,above=of curve,minimum height=18mm] (right)
  {Arithmetic estimates\\
   and geometric reduction\\
   Lemmas~\ref{lem:primeideals}--\ref{lem:disc},
   \ref{lem:components}};

\node[b,below=9mm of weight,text width=6.4cm] (main)
  {Double counting and the exceptional-set bound\\
   Theorem~\ref{thm:main}};

\node[b,below=of main,text width=6.4cm] (cor)
  {Prime specialization and arithmetic progressions\\
   Corollaries~\ref{cor:prime} and~\ref{cor:progression}};

\draw[a] (left)--(fiber);
\draw[a] (right)--(curve);
\draw[a] (fiber.south)--(main.north west);
\draw[a] (curve.south)--(main.north east);
\draw[a] (weight)--(main);
\draw[a] (main)--(cor);

\end{tikzpicture}
\caption{The principal dependencies in the proof.}
\label{fig:dependencies}
\end{figure}

\subsection*{Lean formalization}
The bounds in Theorem~\ref{thm:main} and Corollary~\ref{cor:prime}
have been formalized in Lean~4 under the same GRH hypothesis for
number fields of degree at most $\deg P$. The Lean statements assert
the existence of positive constants independent of $P$ and, in the
first bound, of $T$. The estimates below show that these constants
can be chosen effectively.

The Lean development and build instructions are available at \url{https://github.com/QuanyuTang-alt/hilbert-irreducibility-grh-lean}.
At the verified revision, the corresponding declarations in
\href{https://github.com/QuanyuTang-alt/hilbert-irreducibility-grh-lean/blob/d177e217099ba6c5b7e121109fc0a0facf8ef5bc/Solution.lean}{\texttt{Solution.lean}}
are \nolinkurl{Hilbert326.Revised.exceptional_specializations} and
\nolinkurl{Hilbert326.Revised.prime_specialization}, respectively. The proofs were checked by Comparator with Lean~4.37.0-rc2.
The same proof export was independently checked by Con-Ron and NanoDa.

\subsection*{Statement on AI usage}
The authors acknowledge the use of AI tools for
exploratory discussions and language refinement
during the preparation of this work. ChatGPT assisted
in developing certain technical arguments in the
proof of the main theorem. Codex assisted with the Lean~4 formalization of the main theorem of this paper.

\section{Arithmetic preliminaries}\label{sec:prelim}

All logarithms are natural. The notations $O(\cdot)$ and $\ll$ have
absolute, effective implied constants unless a dependence is indicated.
For a nonzero polynomial with complex coefficients, $H(\cdot)$
denotes the maximum of the absolute values of its coefficients.
We write $\deg$ for total degree and $\deg_Y$ for degree in $Y$.
For a univariate polynomial $f$, we denote its leading coefficient
and discriminant by $\lc(f)$ and $\disc(f)$, respectively.
The notation $\Res_Y$ denotes the resultant with respect to $Y$,
and $\lc_Y$ denotes the leading coefficient with respect to $Y$.

For a number field $K$, let $\OO_K$ be its ring of integers and
let $D_K$ be the absolute value of its discriminant.
We denote the absolute norm of a nonzero ideal $\mathfrak a$
of $\OO_K$ by $\N\mathfrak a$, and the field norm by $\N_{K/\Q}$.
For a rational prime $p$, write $a_K(p)$ for the number of prime
ideals of $\OO_K$ of norm $p$, $\Z_p$ for the ring of $p$-adic
integers, and $\overline{\Fp}$ for an algebraic closure of $\Fp$.

\begin{lemma}\label{lem:primeideals}
Let $K$ be a number field of degree $n$. Assume GRH for $\zeta_K$.
For every real $x\ge3$,
\begin{equation}\label{eq:pnt}
 \sum_{x<p\le2x}a_K(p)\log p
 =x+O\bigl(\sqrt x\,(\log D_K+n\log(2x))\log(2x)\bigr),
\end{equation}
where the sum is over rational primes.
\end{lemma}

\begin{proof}
The effective prime ideal theorem under GRH, originating in the
work of Lagarias and Odlyzko \cite{LO}, gives, in the explicit form
of Greni\'e and Molteni \cite[Corollary~1.3]{GM},
\[
 \psi_K(u)=u+O\bigl(\sqrt u\,(\log D_K+n\log(2u))\log(2u)\bigr)
 \qquad (u\ge3),
\]
where $\psi_K(u)=\sum_{\N\mathfrak p^{\,j}\le u}\log\N\mathfrak p$
and the sum is over nonzero prime ideals and integers $j\ge1$.
In $\psi_K(2x)-\psi_K(x)$, a term with
$\N\mathfrak p^{\,j}=p^k$ and $k\ge2$ has $p\le\sqrt{2x}$.
For a fixed rational prime $p$, summing over $j$ and prime ideals
above $p$ contributes at most $n\log(2x)$: indeed, the contribution
from any one prime ideal is at most $\log(2x)$, and there are at most
$n$ such ideals. Hence all terms with $k\ge2$ contribute
$O(n\sqrt x\log(2x))$. The remaining terms are exactly the sum in
\eqref{eq:pnt}.
\end{proof}

We next recall elementary coefficient estimates from Jensen's formula.
For $0\ne G\in\C[X,Y]$, let
\[
 m(G)=\int_0^1\int_0^1
 \log|G(e^{2\pi i u},e^{2\pi i v})|\,du\,dv
\]
be its logarithmic Mahler measure, and let $\ell(G)$ be the coefficient
of its leading monomial in the lexicographic order with $X>Y$.
The measure is additive on products. Jensen's formula also implies
\begin{equation}\label{eq:mahler}
 \log|\ell(G)|\le m(G),\qquad
 \log H(G)\le m(G)+(\deg_X G+\deg_Y G)\log 2.
\end{equation}
We also write $m$ for the one-variable logarithmic Mahler measure.
For $f(Z)=b\prod_{j=1}^k(Z-\alpha_j)$ with $b\ne0$, expansion of
the product and Jensen's formula give
\[
 H(f)\le |b|\prod_{j=1}^k(1+|\alpha_j|)\le 2^k\exp(m(f)).
\]
Write $G=\sum_{i=0}^D g_i(Y)X^i$ with $g_D\ne0$. Applying Jensen's
formula first in $X$ and then in $Y$ gives
$m(G)\ge m(g_D)\ge\log|\ell(G)|$. For each nonzero $g_i$, applying
the coefficient bound in $X$ for almost every $Y$ on the unit circle
and integrating gives $m(g_i)\le m(G)+D\log 2$. Applying the bound
once more to $g_i$ proves the second inequality in \eqref{eq:mahler}.

By Gauss's lemma, write $P=cF$, where $0\ne c\in\Z[X]$ and
$F\in\Z[X,Y]$ is primitive as a polynomial over $\Z[X]$ and irreducible
in $\Q[X,Y]$. In particular, the integer coefficients of $F$ have
greatest common divisor $1$. We fix this choice for the rest of the
paper and put $a=\ell(F)$.

\begin{lemma}\label{lem:height}
With the preceding notation, $\log(2H(F))\ll M$. Suppose that
\[
 F=aG_1\cdots G_r
\]
is the factorization over $\Qbar$ into absolutely irreducible
polynomials, normalized by $\ell(G_i)=1$. Then $aG_i$ has algebraic
integer coefficients for every $i$, and
\[
 \log\bigl(2+H(\sigma(aG_i))\bigr)\ll M
\]
for every embedding $\sigma$ of its coefficient field into $\C$.
\end{lemma}

\begin{proof}
As $c$ is a nonzero integral polynomial, $m(c)\ge0$. Also
$m(P)\le\log\bigl((d+1)^2H\bigr)$, by the triangle inequality on the
torus. Thus $m(F)\le m(P)$, and the first assertion follows from
\eqref{eq:mahler}.

All the normalized factors satisfy $m(G_i)\ge0$ by \eqref{eq:mahler}.
Since $m(F)=\log|a|+\sum_i m(G_i)$, the same inequalities give
\[
 \log H(aG_i)\le m(F)+2d\log 2\ll M.
\]
The argument applies to every conjugate of $G_i$.

Choose a number field containing the coefficients of all the $G_i$.
At any nonarchimedean place $v$, use the Gauss norm $\|G\|_v$,
the maximum of the $v$-adic absolute values of the coefficients.
It is multiplicative, and $\|G_i\|_v\ge1$ by normalization. Since
$F$ has integral coefficients,
\[
 |a|_v\prod_i\|G_i\|_v=\|F\|_v\le1.
\]
In particular, $\|aG_i\|_v\le1$ at every nonarchimedean place. This shows that the coefficients of $aG_i$ are algebraic integers.
\end{proof}

The integral lattice associated to a binary form was studied by
Birch and Merriman \cite[Lemma~3]{BM}. Its discriminant agrees with
that of the binary form; see also Wood \cite[\S2.1]{Wood} for the
explicit basis and the associated ring. We include a brief proof adapted to non-monic polynomials, without
the loss incurred by rescaling roots.

\begin{lemma}\label{lem:disc}
Let $f\in\Z[Y]$ be squarefree of degree $n\ge1$ with leading coefficient
$b\ne0$. Write the finite separable $\Q$-algebra
$\Q[Y]/(f)=\prod_{i=1}^k K_i$ as a product of number fields.
Then
\begin{equation}\label{eq:disc}
 \sum_{i=1}^k\log D_{K_i}\le \log|\disc(f)|,
 \qquad
 \log|b\disc(f)|\ll n\log(2nH(f)).
\end{equation}
For a rational prime $p\nmid b\disc(f)$, the number of distinct roots
of $f\bmod p$ in $\Fp$ is $\sum_i a_{K_i}(p)$.
\end{lemma}

\begin{proof}
Write $f=bY^n+b_1Y^{n-1}+\cdots+b_n$, and let $\theta$ be the image
of $Y$ in $\Q[Y]/(f)$. For $1\le j\le n-1$, put
\[
 \beta_j=b\theta^j+b_1\theta^{j-1}+\cdots+b_{j-1}\theta.
\]
These elements are integral in the product of number fields. To see
this, consider any component and any nonarchimedean absolute value.
If $|\theta|_v\le1$, integrality is immediate. Otherwise the equation
$f(\theta)=0$ gives
\[
 \beta_j=-b_j-b_{j+1}\theta^{-1}-\cdots-b_n\theta^{j-n},
\]
which is again integral at $v$.

The elements $1,\beta_1,\ldots,\beta_{n-1}$ form a $\Q$-basis and
span a full-rank lattice $\Lambda$ in $\prod_i\OO_{K_i}$. Its
trace discriminant is $\disc(f)$: the change of basis from the
power basis has determinant $b^{n-1}$, and the power-basis
discriminant is the square of the Vandermonde determinant of the
roots of $f$. Consequently,
\[
 |\disc(f)|=[\textstyle\prod_i\OO_{K_i}:\Lambda]^2\prod_i D_{K_i}.
\]
The convention for a polynomial of degree one is $\disc(f)=1$.
This proves the first inequality in \eqref{eq:disc}. The second
follows from the identity $|b\disc(f)|=|\Res(f,f')|$ and Hadamard's
inequality applied to the Sylvester matrix, whose order is $2n-1$
and whose entries have absolute value at most $nH(f)$.

If $p\nmid b\disc(f)$, then $\Lambda\otimes\Z_p$ equals
$\prod_i(\OO_{K_i}\otimes\Z_p)$ by the discriminant identity. Since
$b$ is a $p$-adic unit, the triangular change of basis gives
$\Lambda\otimes\Z_p=\Z_p[\theta]$. Reducing modulo $p$ identifies
$\Fp[Y]/(\overline f)$ with the product of the residue fields of
the prime ideals above $p$ (the polynomial is squarefree modulo $p$).
The factors isomorphic to $\Fp$ give exactly the claimed root count.
\end{proof}

\section{Prime averages for individual specializations}\label{sec:fibers}

Put $n=\deg_Y F=\deg_Y P$ and let $\mathcal E\subset\Z$ be the
set of integer zeros of the nonzero polynomial
\[
 c(X)\lc_Y(F)\Res_Y(F,\partial F/\partial Y).
\]
Here the resultant is taken in the variable $Y$; it is nonzero because
$F$ is irreducible over $\Q(X)$, of positive degree, in characteristic
zero. The Sylvester determinant gives $\#\mathcal E\ll d^2$.
For $t\notin\mathcal E$, the polynomial $F(t,Y)$ is squarefree of
degree $n$, and $P(t,Y)$ is a nonzero scalar multiple of it. Let $k_t$
be the number of irreducible factors of $F(t,Y)$ over $\Q$ for such $t$.
For any rational prime $p$ and any integer $t$, put
\[
 R_p(t)=\#\{y\in\Fp:F(t,y)=0\}.
\]
In particular, if the reduced polynomial is identically zero,
$R_p(t)=p$.

\begin{proposition}\label{prop:fiber}
Assume GRH for number fields of degree at most $d$. For $x\ge3$ and
$t\notin\mathcal E$, put
$B(t,x)=M+\log(2x)+\log(2+|t|)$. Then
\begin{equation}\label{eq:fiber}
 \sum_{x<p\le2x}R_p(t)\log p
 \ge k_t x-O\bigl(d^2 B(t,x)\bigl(\sqrt x\log(2x)+d\bigr)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Write $f=F(t,Y)$ and $b=\lc(f)$. Lemma~\ref{lem:height} gives
\[
 \log(2H(f))\ll M+d\log(2+|t|).
\]
Apply Lemma~\ref{lem:disc} to $f$ and write
$\Q[Y]/(f)=\prod_{i=1}^{k_t}K_i$. Then
\[
 \sum_i [K_i:\Q]=n\le d,\qquad
 \sum_i\log D_{K_i}\le\log|b\disc(f)|\ll d^2B(t,x).
\]
At every prime not dividing $b\disc(f)$, Lemma~\ref{lem:disc}
identifies $R_p(t)$ with $\sum_i a_{K_i}(p)$. At the remaining
primes use $R_p(t)\ge0$ and $\sum_i a_{K_i}(p)\le d$. Their total
logarithmic weight is at most $\log|b\disc(f)|$.
Summing \eqref{eq:pnt} over the fields $K_i$ and subtracting the
possible loss at these primes proves \eqref{eq:fiber}.
\end{proof}

\section{Prime averages for the plane curve}\label{sec:curve}

For each rational prime $p$, let
\[
 N_p=\#\{(x,y)\in\Fp^2:F(x,y)=0\}.
\]
Because $F$ is primitive over $\Z$, its reduction is not the zero
polynomial for any prime $p$. The elementary polynomial zero bound
therefore gives $N_p\le dp$ for every $p$.

We first control the reduction of the geometric irreducible components
of $F=0$. The absolute factorization in Lemma~\ref{lem:height} has no
repeated factors, and the normalized factors form a single orbit under
$\operatorname{Gal}(\Qbar/\Q)$: the product over any orbit is a
rational polynomial, so irreducibility over $\Q$ implies both
assertions. Their common total degree $e$ satisfies $re=\deg F\le d$.

\begin{lemma}\label{lem:components}
There exist a number field $L$ of degree $r\le d$ and a finite set
$\mathcal S$ of rational primes such that
\begin{equation}\label{eq:bad}
 \log D_L\ll d^2M,\qquad \sum_{p\in\mathcal S}\log p\ll d^2 M.
\end{equation}
For $p\notin\mathcal S$, the reduction of $F$ has exactly $r$ distinct
absolutely irreducible factors of degree $e$ over
$\overline{\Fp}$, of which exactly $a_L(p)$ are defined over $\Fp$
when normalized to have leading coefficient $1$.
\end{lemma}

\begin{proof}
Let $L$ be the field generated over $\Q$ by the coefficients of
$G_1$. The orbit description above implies $[L:\Q]=r$. Denote the
coefficients of $aG_1$ by $u_1,\ldots,u_s$, with zeros included if
necessary; thus $s\le(d+1)^2$. By Lemma~\ref{lem:height}, they are
algebraic integers, and every conjugate of every $u_j$ has absolute
value at most $\exp(CM)$ for an absolute constant $C$.

There is a linear combination
$\alpha=\sum_{j=1}^s m_j u_j$ with integers $0\le m_j\le r^2$
whose values at the $r$ embeddings of $L$ into $\C$ are all distinct.
Indeed, for each pair of distinct embeddings the forbidden
combinations lie in a proper hyperplane, because the $u_j$ generate
$L$. Each such hyperplane meets the grid $\{0,\ldots,r^2\}^s$ in at
most $(r^2+1)^{s-1}$ points, and there are fewer than $r^2+1$ pairs.
Hence $\alpha$ generates $L$ and is integral. If $g$ is its monic
minimal polynomial, every root of $g$ has absolute value at most
$\exp(C'M)$ for an absolute $C'$. The product formula for its
polynomial discriminant yields
\[
 \log|\disc(g)|\ll r^2 M.
\]
In particular, $D_L\le |\disc(g)|$ by the discriminant-index formula.

For the absolute irreducibility of the reductions, we use the
effective Noether forms of Ruppert \cite{Ruppert}; see also
Gao \cite{Gao} for related irreducibility criteria in positive
characteristic. By \cite[Theorem~1]{BCN}, for $e\ge2$ there is a
finite family of integral polynomials $\Phi$ in the coefficient
variables of a bivariate polynomial of total degree at most $e$,
satisfying
\[
 \deg\Phi\le e^2-1,\qquad
 \|\Phi\|_1\le e^{3e^2-3}
 \left(\binom{e+2}{2}2^e\right)^{e^2-1}.
\]
Here $\|\Phi\|_1$ denotes the sum of the absolute values of the
coefficients of $\Phi$. Over a field of characteristic zero, their
simultaneous vanishing characterizes polynomials that are not
absolutely irreducible of degree $e$.

We shall only need the following one-sided implication in arbitrary
characteristic: if one of these integral forms is nonzero on the
coefficient tuple of a polynomial of degree at most $e$, then that
polynomial has degree $e$ and is absolutely irreducible.

To verify this, first observe that every such form vanishes
identically upon setting all coefficient variables of total degree
$e$ equal to zero. Indeed, this identity holds over $\C$ and hence
over $\Z$. Next, for each $1\le j\le e-1$, let $U$ and $V$ be
polynomials of total degrees at most $j$ and $e-j$, respectively,
with independent indeterminate coefficients. The polynomial
obtained by evaluating $\Phi$ on the coefficient tuple of $UV$
is identically zero: over $\C$, it vanishes on the Zariski-open
dense subset on which $U$ and $V$ have degrees exactly $j$ and
$e-j$. As this is an identity over $\Z$, it remains valid after
reduction in every characteristic. Applying these identities
over the algebraic closure of the field in question proves the
claimed implication.

For $e\ge2$, choose a form $\Phi$ as above such that
$\eta=\Phi(aG_1)\ne0$, where $\Phi$ is evaluated on the coefficient
tuple of $aG_1$. Then $\eta\in\OO_L$. For each embedding
$\sigma:L\hookrightarrow\C$, the bounds on $\Phi$ and
Lemma~\ref{lem:height} give
\[
 \log|\sigma(\eta)|
 \le \log\|\Phi\|_1+(e^2-1)\log\bigl(2+H(\sigma(aG_1))\bigr)
 \ll e^2 M,
\]
since $e\le d\le M$. For $e=1$, set $\eta=1$. In both cases,
\[
 \log|\N_{L/\Q}(\eta)|\ll r e^2 M\le d^2 M.
\]

Take $\mathcal S$ to consist of the primes at most $d^2$ and the
prime divisors of the nonzero integer
$a\disc(g)\N_{L/\Q}(\eta)$. Its logarithmic weight satisfies
\eqref{eq:bad}, using $\log|a|\ll M$ and the elementary bound
$\sum_{p\le d^2}\log p\ll d^2\log(2d)$. For $p\notin\mathcal S$,
reduce all conjugates of $G_1$ at a prime above $p$ in a common
number field containing their coefficients. Since $p\nmid a$, each
$G_i$ is integral there and retains its leading monomial with
coefficient $1$. If $e=1$, each reduction is therefore linear.
If $e\ge2$, the condition $p\nmid\N_{L/\Q}(\eta)$ ensures that
$\Phi$ is nonzero on the reduction of every $aG_i$. Since $a$ is
a unit at this prime, the reductions of the $G_i$ are again
absolutely irreducible of degree $e$. In both cases they are distinct,
as the corresponding linear combinations of the coefficients of
the $aG_i$ give the distinct roots of $g\bmod p$. Hence $F\bmod p$
has exactly $r$ geometric components.

The permutation of the reduced factors induced by the $p$-power
Frobenius on their coefficients agrees with its permutation of the
roots of $g\bmod p$: the correspondence is the linear combination
of coefficients of $aG_i$ defining the corresponding conjugate of
$\alpha$. This correspondence is bijective and is defined over $\Fp$.
Consequently the number of fixed normalized factors is the number of
roots of $g$ in $\Fp$, which is $a_L(p)$ by Lemma~\ref{lem:disc}.
\end{proof}

\begin{proposition}\label{prop:curve}
Assume GRH for number fields of degree at most $d$. For $x\ge3$,
\begin{equation}\label{eq:curve}
 \sum_{x<p\le2x}\frac{N_p}{p}\log p
 \le x+O\bigl(d^2(M+\log(2x))
             (\sqrt x\log(2x)+d)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Use the field $L$ and the set $\mathcal S$ of
Lemma~\ref{lem:components}. For $p\notin\mathcal S$, each geometric
component defined over $\Fp$ has at most
$p+1+(e-1)(e-2)\sqrt p$ rational points, by applying the Weil bound
for singular projective plane curves in the form of Aubry and Perret
\cite[Corollary~2.5]{AP} to its projective closure.
A rational point lying on a component not fixed by Frobenius also
lies on its distinct Frobenius conjugate. By B\'ezout's theorem,
the number of points in all pairwise intersections of distinct
components is at most $\binom r2 e^2\le d^2/2$. Since
$r e^2\le d^2$, these observations give
\[
 N_p\le a_L(p)p+O(d^2\sqrt p).
\]
The same estimate need not hold at the excluded primes, but
$N_p/p\le d$ for all of them. Their contribution to the upper bound
is at most $d\sum_{p\in\mathcal S}\log p\ll d^3M$.
The total point-counting error at good primes is
$O(d^2\sqrt x\log(2x))$, by the elementary bound on the number of
integers in $(x,2x]$. Now apply \eqref{eq:pnt} to $L$, which has
degree at most $d$ and $\log D_L\ll d^2M$ by \eqref{eq:bad}.
This proves \eqref{eq:curve}.
\end{proof}

\section{Double counting and the main theorem}\label{sec:proof}

\begin{lemma}\label{lem:weight}
Let $T\ge1$ be an integer, and define
\[
 w(u)=\begin{cases}
 (\sin(\pi u)/(\pi u))^2,&u\ne0,\\
 1,&u=0,
 \end{cases}
 \qquad w_t=w\bigl((t-T/2)/T\bigr)\quad(t\in\Z).
\]
For integers $q$ with $1\le q\le T$ and any integer $a_0$,
\begin{equation}\label{eq:period}
 \sum_{t\equiv a_0\bmod q} w_t=\frac{T}{q}.
\end{equation}
Moreover, $w_t\ge4/\pi^2$ for $1\le t\le T$, $0\le w_t\le1$
for all $t$, and
\begin{equation}\label{eq:moment}
 \sum_{t\in\Z}w_t\bigl(M+\log(2T)+\log(2+|t|)\bigr)
 \ll T\bigl(M+\log(2T)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
With the convention $\widehat w(\xi)=\int_{\R}w(u)e^{-2\pi i u\xi}\,du$,
the Fourier transform of $w$ is $(1-|\xi|)_+$, where $z_+=\max(z,0)$.
This follows by convolving the indicator of $[-1/2,1/2]$ with itself.
The periodization of $u\mapsto w((u-T/2)/T)$ with period $q$ is
continuous, since the summands have quadratic decay uniformly on a
period. Its $k$th Fourier coefficient is
\[
 \frac{T}{q}e^{-2\pi i k(T/2)/q}
 \bigl(1-|k|T/q\bigr)_+\qquad(k\in\Z).
\]
All nonconstant coefficients vanish when $q\le T$. Uniqueness of
Fourier coefficients for continuous periodic functions gives
\eqref{eq:period}; in particular $\sum_{t\in\Z}w_t=T$.
The lower bound on $[1,T]\cap\Z$ follows from
$\sin v\ge2v/\pi$ for $0\le v\le\pi/2$, and the upper bound from
$|\sin v|\le |v|$.

For $|t|\le2T$, the factor multiplying $w_t$ in \eqref{eq:moment}
is $O(M+\log(2T))$, and the total weight is at most $T$.
For each integer $h\ge1$, put $A_h=\{t\in\Z:2^hT<|t|\le2^{h+1}T\}$.
For $t\in A_h$ we have $|t-T/2|\ge |t|/2$, so
$w_t\ll T^2/t^2\ll 2^{-2h}$. Since $\#A_h\ll 2^hT$ and
$\log(2+|t|)\ll\log(2T)+h$ on $A_h$, we obtain
\[
 \sum_{t\in A_h}w_t\bigl(M+\log(2T)+\log(2+|t|)\bigr)
 \ll T2^{-h}\bigl(M+\log(2T)+h\bigr).
\]
Summing over $h\ge1$ proves \eqref{eq:moment}.
\end{proof}

We now prove Theorem~\ref{thm:main}.

\begin{proof}
It suffices to consider $T\ge\max(12,4d^2)$, since for smaller $T$
the asserted upper bound follows from $E_P(T)\le T$ by increasing
its absolute constant. Set $x=T/4$ and $B=M+\log(2T)$.
Let $J_T$ count the integers $t\in[1,T]\setminus\mathcal E$ for
which $F(t,Y)$ is reducible. Then $E_P(T)\le J_T+O(d^2)$, and
$k_t\ge1$ for every $t\notin\mathcal E$, with $k_t\ge2$ on the
integers counted by $J_T$.

Consider the absolutely convergent sum
\[
 S=\sum_{t\in\Z}w_t\sum_{x<p\le2x}R_p(t)\log p.
\]
Absolute convergence follows from $0\le R_p(t)\le p$ and
$\sum_t w_t=T$. Since $R_p(t)$ depends only on $t\bmod p$, and
$\sum_{a_0\bmod p}R_p(a_0)=N_p$, the identity \eqref{eq:period}
gives
\begin{equation}\label{eq:double}
 S=T\sum_{x<p\le2x}\frac{N_p}{p}\log p.
\end{equation}
Applying Proposition~\ref{prop:curve} to \eqref{eq:double}, and using
$d\le\sqrt x$ and $x=T/4$, yields
\begin{equation}\label{eq:upper}
 S\le Tx+O(T^{3/2}d^2 B\log(2T)).
\end{equation}

On the other hand, discard the nonnegative contribution of
$t\in\mathcal E$. By Proposition~\ref{prop:fiber} and the first
moment bound \eqref{eq:moment}, we obtain
\[
 S\ge x\sum_{t\notin\mathcal E}w_t k_t
       -O(T^{3/2}d^2 B\log(2T)).
\]
By Lemma~\ref{lem:weight}, $\#\mathcal E\ll d^2$, and the definition
of $J_T$,
\[
 \sum_{t\notin\mathcal E}w_t k_t
 \ge T-O(d^2)+\frac4{\pi^2}J_T.
\]
Comparing the resulting lower bound with \eqref{eq:upper} and
using $x=T/4$, we conclude that
\[
 J_T\ll d^2+\sqrt T\,d^2 B\log(2T).
\]
Together with the estimate for $E_P(T)$ in terms of $J_T$, this
proves \eqref{eq:main}.
\end{proof}

We next prove Corollary~\ref{cor:prime}.

\begin{proof}
Let $C\ge2$ be an absolute constant to be chosen and set
\[
 T=\left\lceil C d^4 M^2\bigl(\log(2M)\bigr)^4\right\rceil.
\]
The elementary Chebyshev lower bound gives $\pi(T)\gg T/\log(2T)$,
where $\pi(T)$ is the number of rational primes at most $T$.
By Theorem~\ref{thm:main},
\[
 \frac{E_P(T)}{\pi(T)}\ll
 \frac{d^2(M+\log(2T))(\log(2T))^2}{\sqrt T}.
\]
Since $1\le d\le M$ and $M\ge2$, we have
$\log(2T)\ll(1+\log C)\log(2M)$ and
$M+\log(2T)\ll(1+\log C)M$, uniformly in $P$. The right-hand side
is therefore $O((1+\log C)^3/\sqrt C)$.
Choosing an absolute $C$ sufficiently large makes the ratio less
than $1$. At least one prime at most $T$ is not counted by $E_P(T)$,
which proves \eqref{eq:primebound}.
\end{proof}

We conclude this section with a straightforward extension to
arithmetic progressions. The conclusion concerns primality of the index in the
progression, not necessarily primality of the specialization itself.

\begin{corollary}\label{cor:progression}
Under the hypotheses of Theorem~\ref{thm:main}, let $m\ge1$ and
$0\le a_0<m$ be integers. There is a prime $u$ satisfying
\[
 u\ll d^4 M_m^2\bigl(\log(2M_m)\bigr)^4,
 \qquad M_m=M+d\log(2m),
\]
such that $P(a_0+mu,Y)$ is irreducible over $\Q$ and has degree
$\deg_Y P$. The implied constant is absolute and effective.
\end{corollary}

\begin{proof}
The polynomial $Q(X,Y)=P(a_0+mX,Y)$ has total degree $d$, the same
$Y$-degree as $P$, and is irreducible in $\Q(X)[Y]$ because the
substitution $X\mapsto a_0+mX$ is an automorphism of $\Q(X)$.
The binomial theorem gives
$H(Q)\le (d+1)^2 H(P)(2m)^d$.
In particular, $2+d+\log(2H(Q))\ll M_m$.
Apply Corollary~\ref{cor:prime} to $Q$.
\end{proof}

\renewcommand{\bibliofont}{\small}

\end{document}